\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={Feeding directions and invasion cycles on paths}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks[2]
\begin{document}
\title[Feeding directions and invasion cycles on paths]{Feeding directions and invasion cycles on paths}
\author{Deposited by Josh Winters}
\date{29 December 2026}
\begin{abstract}
For a path of predator--prey interactions, call a vertex a turn if
it eats both neighbours or is eaten by both. We prove that a strict
cycle of community replacements is possible for some self-limited
Lotka--Volterra parameters exactly when two turns are three edges
apart or at least five edges apart. The proof uses a comparison at
minimum resource abundance and an insertion of two persistent species
that preserves all old rates. We obtain the same criterion for a directed
segment with branching ends. With just two turns, requiring the
intermediate consumers above the first to depend on their prey excludes
cycles at every separation.
\end{abstract}
\maketitle

\section{Which directions permit a cycle?}

On seven species consider a path whose only turns are the two vertices
next to its endpoints. No choice of interaction strengths or intrinsic
growth rates permits a cycle of invasions. Shorten the directed segment
between these turns by one edge, or lengthen it by one, and a cycle
becomes possible. Here we determine exactly when this happens on paths
of arbitrary length.

Acyclicity enters tests of permanence \cite{HS}. The question of which
food webs guarantee it was raised by Spaak and Schreiber \cite{SS},
who also discuss specialist consumers. Senge \cite[Sections 2 and 8]{S}
constructed a strict cycle on a six-species path and left the
classification by feeding direction open. We allow every species to
limit itself, impose no bounds on interaction strengths and initially
allow growth even without the listed prey. We address prey dependence
in Section~\ref{dep}.

Let $0,\ldots,n-1$ be the species along a path with dynamics $x_i'=x_i r_i$. Write
$r_i=b_i-d_i x_i+\sum_{j\sim i}K_{ij}x_j$, with $b_i$ real and $d_i>0$.
Each edge has $K_{ij}K_{ji}<0$, with $K_{ij}>0$ if $i$ eats $j$.
A community is a vector $x\ge0$ with $r_i(x)=0$ wherever $x_i>0$.
A \emph{departure arrow} between distinct communities $x,y$ requires
$r_i(y)\le0$ whenever $x_i>0=y_i$. A \emph{strict invasion arrow}
requires strict inequality there and $r_j(x)>0$ whenever $x_j=0<y_j$.
Several species may change at once. The graph describes equilibrium
replacements. Its cycles need not be periodic orbits.

A \emph{turn} is an interior vertex that eats both neighbours or is
eaten by both. Its separation from another turn is their graph distance.

\begin{theorem}\label{path}
Fix the feeding directions. If two turns have separation three or at least
five, an open set of parameters gives a strict cycle with one arrival and
one loss per step. In every other case the departure graph is acyclic for every parameter choice.
\end{theorem}

For $n\ge6$ this leaves exactly $12n-48$ of the $2^{n-1}$ labelled
directions that always exclude cycles. Information about consecutive
turns alone can be insufficient. For instance turns at $1,3,5,7$
have successive gaps two, yet the outer pair permits a cycle.

Writing $+$ for an edge on which the left species eats the right one,
the three examples in the opening paragraph can be read directly:
\[
\begin{array}{ccl}
\text{sign word}&\text{gap}&\text{conclusion}\\
-+++-&3&\text{a strict cycle is possible}\\
-++++-&4&\text{acyclic for every parameter choice}\\
-+++++-&5&\text{a strict cycle is possible}.
\end{array}
\]
In these arrays each sign denotes a separate edge. On trees a positive
diagonal row scaling makes the symmetric part of the interaction matrix
negative definite \cite{R,S}. Thus the connection criterion of
Bortolan et al.\ \cite[Theorem 3.2]{B} applies. It requires positive
entry rates and nonpositive departure rates, so the same dichotomy
holds for their connection graph.

\section{What the two ends force}

Multiply the rate rows by positive numbers to make $K$ skew, choosing
one multiplier at a root and propagating ratios along edges. This also works on any tree.
This preserves all signs. The positive diagonal $D$ of damping gives
\[
 (y-x)^\top(r(y)-r(x))=-(y-x)^\top D(y-x)<0\quad(x\ne y).
\]
Thus a support determines at most one community. Inside a set $S$ of
permitted species call a community saturated if supported in $S$ and every
missing member of $S$ has nonpositive rate. Such a community cannot have
a departure arrow to another community supported in $S$. Each term on
the left would be nonnegative by saturation and the departure condition.

\begin{lemma}[Specialists]\label{special}
On a tree where every species has at most one prey, every closed
departure walk is constant. The same holds with at most one predator.
\end{lemma}
\begin{proof}
In the first case root at the unique basal species. Children eat their
parent. Fix the abundance of a parent and a permitted set in a descendant
branch. There is a unique saturated solution there, with every coordinate
continuous and nondecreasing in that abundance. Indeed a forbidden branch
root is zero. At a permitted one, with abundance $u$, the damping $d u$
plus the total pressure of its children is continuous, strictly increasing
and unbounded on $u\ge0$ by induction. Invert this function at the intrinsic
growth plus input from the parent, clipping to zero if the value is at or
below the function's minimum. Descendants follow by composition.

Induct now on tree size. Unused vertices can be removed, since a closed
walk projects to closed walks on the components. Let $m$ be the minimum
basal abundance. On the remaining forest replace each row by the
saturated solution at fixed input $m$ on the set of its originally present nonbasal species. For
consecutive supports $S,T$ there, the actual target at the actual input
is saturated on $S\cup T$, by departure. Reducing the input to $m$ keeps
$S\setminus T$ absent by monotonicity. Thus the union solution at $m$
equals the $T$ solution and the projected step is a departure or equality.
The projections coincide by induction. Every species occurred, so this
common solution is saturated on the entire forest. At an arrival to $m$
it equals the actual restriction. The basal rate is zero if $m>0$, and
nonpositive if $m=0$ by choosing an arrival from positive abundance.
The entire community is saturated, precluding a nonconstant walk.
A singleton with positive equilibrium cannot leave, starting the induction.

In the second case root at the unique top predator. A decrease requires some prey
to decrease, since the target rate is nonpositive and damping has fallen.
This propagates downwards whenever the predator did not increase, reaching
a leaf where a decrease is impossible. Thus the root is nondecreasing and
hence constant on a closed walk. Repeat down the tree.
\end{proof}

Call a turn \emph{top} if it eats both neighbours and \emph{basal} otherwise.
An outermost turn has an outer directed chain ending at a path endpoint.
All maxima and minima below are over the rows of a finite closed
departure walk. We use vertex names for their abundances.
At an outermost top turn $x$ with inner prey $w$, a decrease of $x$
requires a decrease of $w$, by the last propagation argument along the
outer chain.

At an outermost basal turn $y$ with inner predator $u$,
\[
                 u=\max u\quad\Longrightarrow\quad y=\min y .
\]
Indeed, project only the outer predator chain at $\min y$ as in
Lemma~\ref{special}. The projections coincide, so the outer predator has
a common lower bound attained at each minimum of $y$. At a step down to
that minimum the rate at $y$ is nonpositive, including when $y$ vanishes. At any larger $y$ its rate
is zero with strictly greater damping and at least as much outer pressure.
Thus $u$ is strictly smaller there. We use the argument when $y$ varies.

\begin{lemma}[A return after absence]\label{middle}
Let $c$ eat $y$ and have sole predator $x$, an outermost top turn with
inner prey $c$. Suppose $y$ is the only prey of $c$. On any step ending
at the minimum of $y$, the abundance of $c$ cannot increase.
\end{lemma}
\begin{proof}
An increase would force $x$ not to decrease. If $c$ was positive,
compare balances. Food did not increase, pressure did not decrease and
damping increased. If $c$ was absent, use its last departure. From that
target until the new appearance $x$ cannot decrease, since $c$ stays at
zero and then increases. At departure $y$ was at least as high and $x$
at most as high. The nonpositive departure rate at zero rules out positive
abundance now.
\end{proof}

\section{Excluding all remaining patterns}

Induct on length. If any coordinate is constant along an alleged nonconstant closed walk, delete it, absorbing its
constant input into its neighbours' intercepts. Projecting to the shorter
paths preserves the departure condition, allowing repetitions. No new turn
or separation arises. Thus assume all coordinates vary. With zero or one
turn use Lemma~\ref{special}. Otherwise the span of the turns is one, two
or four. At span four the positions immediately inside the extremes are
forbidden by separation three. Hence there are two turns, or three with
successive gaps $1,1$ or $2,2$. Their types alternate.

\subsection*{Two turns}
Write the directed segment in order from basal $y$ to top $x$.
At distance one, wherever $x$ is maximal, $y$ is minimal, so $x$ cannot
decrease on the next step. At distance two write $y,c,x$. Wherever $c$
is maximal, $y$ is minimal, so $c$ could not have increased into that row
by Lemma~\ref{middle}. Propagate backwards. Each gives constancy.

At distance four write $y,u,v,w,x$. Take a step down to the minimum of
$v$. By Lemma~\ref{middle}, $w$ cannot increase. Therefore $u$ must
decrease. At the target $u$ is strictly below its maximum with nonpositive
rate, even if it just left. Compare with a row where $u$ is maximal.
There $y$ is minimal and $v$ is at least as high as at the target.
Thus $u$ at the target has at least as much food, at most as much predation
and strictly less damping than at a positive equilibrium of $u$. Its rate
is strictly positive, a contradiction.

\subsection*{Three turns with gaps one}
For a basal middle turn $y$ write its rate as $b_y-d_y y-\Psi$, where
$\Psi$ is total predation. If $y$ does not fall, neither outer top predator
falls. If $y$ falls, its source rate is zero and target rate nonpositive,
so $\Psi$ rises by at least $d_y$ times the fall, even at departure.
Thus $\Psi$ never falls. Closure forces it constant, ruling out any fall
of $y$ and hence any variation.
If the middle turn is top, both prey attain their minima wherever it is
maximal, so that maximum persists.

\subsection*{Three turns with gaps two}
If the middle turn is basal, neither of its predators can increase on a
step down to its minimum by Lemma~\ref{middle}. Reduced damping then
forces a positive target rate, impossible.
For a middle top turn $x$ write the two branches $y_i,c_i,x$ for $i=1,2$.
Set $M_i=\max c_i$, and denote $x$ at this maximum by $A_i$. It is
well defined since $y_i$ is minimal there and $M_i>0$. Comparison with
that balance gives
\[
 c_i>0\ \Rightarrow\ x\ge A_i,\qquad
 0<c_i<M_i\ \Rightarrow\ x>A_i .
\]
At a departure of $c_i$ we also have $x>A_i$. Thus $x$ cannot depart.
On a step to zero neither prey could leave, and any prey present at the
target must be maximal. Neither prey could have decreased. Consequently
$x$ is always positive.

Relabel so $A_1\ge A_2$. At a departure of $c_1$ we would have $x>A_1$,
though the only possible food left is $c_2$ at or below $M_2$.
At a row with $c_2=M_2$, $x$ equals $A_2$ and has at least as much food.
This contradicts the two positive balances. Thus $c_1$ is always present.
At $c_2=M_2$ this forces $A_2=A_1$ and $c_1=M_1$. Both prey are maximal
there, so $x$ is maximal there. Yet $x\ge A_1$ everywhere. This proves
constancy and finishes the exclusion.

\section{Explicit strict cycles}

For each row of the table take $d_i=1$ and $|K_{i,i+1}|=10$ with $K$
skew. A plus sign means $i$ eats $i+1$. Each support is given by the
integer $\sum_{i:x_i>0}2^i$. Successive masks give arrows, including the
last back to the first.
\begin{center}\small
\renewcommand{\arraystretch}{1.16}\begin{tabular}{lll}
\toprule
Signs & Growth rates $b$ & Support cycle\\
\midrule
\texttt{+\,-\,-\,+\,-}&$-2,2,-1,-2,2,-1$&$30,27,51,54$\\
\texttt{-\,+\,-\,+\,-}&$2,-6,3,-12,3,-11$&$30,27,51,54$\\
\texttt{+\,-\,-\,-\,+}&$-2,2,-1,1,-2,2$&$30,27,51,54$\\
\texttt{-\,+\,-\,-\,+}&$2,-4,10,1,-9,2$&$30,27,51,54$\\
\midrule
\texttt{+\,-\,-\,-\,-\,+\,+\,-}&$-1,33,3,3,2,-33,3,33,-1$&$251,499,502,446,415,223$\\
\texttt{-\,+\,+\,-\,-\,+\,+\,-}&$4,-17,2,18,1,-17,1,18,-1$&$254,502,499,443,415,223$\\
\texttt{-\,+\,+\,+\,+\,+\,+\,-}&$10,-48,5,1,2,2,5,51,-1$&$254,502,499,443,415,223$\\
\texttt{-\,+\,+\,-\,-\,-\,-\,+}&$6,-28,3,30,1,1,3,-28,6$&$415,446,502,499,251,223$\\
\bottomrule
\end{tabular}
\end{center}
For direct verification set missing coordinates to zero and solve
$(I-K)_{SS}x_S=b_S$ at each support $S$. Check positivity, the positive
rates of entrants and the negative target rates of leavers. All these tests are rational. Equivalently one may replace each
inverse by its adjugate and suppress the positive determinant in
the sign tests. For example the seventh row
has respective minimum margins $1/101,990/101,15/101$. Its only turns
are six edges apart. Reversing the vertex order reverses the sign string
and changes each sign. For each row, each successive mask
removes one bit and adds one, and the union of the masks is the full set.

\section{Extending the witnesses}

Replace an edge with signed coefficient $k=K_{ij}$ by the path $i,u,v,j$.
Choose coefficients $a=K_{iu},h=K_{uv}$ of magnitude one and
$c=K_{vj}=k(1+\delta^2)/(ah)$, with the opposite coefficients their
negatives. The product of the three signs must equal the old sign.
Give $u,v$ damping $\delta>0$ and growth rates $(\delta-h)L,(\delta+h)L$.
Their equilibria are
\[
 \binom{x_u}{x_v}=\binom{L}{L}
 +\frac{1}{1+\delta^2}\begin{pmatrix}\delta&h\\-h&\delta\end{pmatrix}
 \binom{-a x_i}{c x_j}.
\]
Large $L$ makes both positive throughout the finite cycle. Substitution
adds cross coefficient $ahc/(1+\delta^2)=k$, its opposite in the other
row, and extra damping $\delta a^2/(1+\delta^2),\delta c^2/(1+\delta^2)$.
Subtract these amounts from the old damping and adjust endpoint growth
rates by $-aL,+cL$. Small enough $\delta$ keeps both dampings positive.
All old rates are preserved, including absent-species rates.

Take one edge beyond each of the two chosen turns. For odd separation
at least three, keep all four edges incident to the turns and collapse
the odd number of edges in between to their product sign. The result is
one of the first four rows or a reversal. Restore the edges by repeated
insertions.

For even separation at least six, assume no odd separation of at least
three is available. All intermediate turns must have the same parity as
the chosen turns. Otherwise the two distances to them are odd and one
is at least three. Thus the intervening signs occur in equal pairs,
starting at the first turn. Reduce the gap to six by replacing a pair
incident to neither turn (available at gap eight or more) and one
adjacent edge by that adjacent sign.
The three remaining pairs have eight sign choices. The outer signs are
forced. The last four rows and their reversals exhaust these choices.
Restore the original path by insertion. Each step still has one entrant
and one loss. Extra vertices can stay absent. Alternatively start them
decoupled with unit damping and growth, present throughout, then restore
the prescribed edges with sufficiently small skew magnitudes. All support
matrices are invertible and the finitely many strict signs persist by
continuity. The same construction works in any tree containing this oriented path.
Thus an open set works with every species present at least once and
$A+A^\top$ negative definite for the interaction matrix $A=K-D$.

\subsection*{Counting and minimality}
For $n\ge6$ the turn sets that avoid the criterion have spans
$0,1,2,4$, with the empty set counted at zero. Their respective counts
are $n-1,n-3,2(n-4),2(n-6)$. Each has two initial signs. Exactly
$12n-48$ of the $2^{n-1}$ directions therefore force acyclicity.
For every $n\ge8$, take just two turns at $1$ and $n-2$.
No proper subpath retains both. Thus no bounded list of literal cyclic
subpaths can detect all such orientations.

\section{Branching ends and prey dependence}\label{dep}

Let $c_0=y,c_1,\ldots,c_L=x$ be a directed segment in a tree,
with $c_i$ eating $c_{i-1}$ for $1\le i\le L$. Each interior vertex
has degree two. At each end require at least one other neighbour.
In each branch extending from $y$ every child eats its parent. In
each branch extending from $x$ every parent eats its children.
Both the depth and the number of children are arbitrary. A path with
exactly two turns has this form.

\begin{corollary}\label{branches}
For this family a strict cycle is possible exactly when $L=3$ or
$L\ge5$. At all other lengths even the departure graph is acyclic.
\end{corollary}
\begin{proof}
Extend the segment by one edge at each end. Existence follows from
Theorem~\ref{path} by keeping off-path species absent. For exclusion
suppose a nonconstant closed walk exists. A constant segment vertex
could be removed, absorbing its fixed input. On the $y$ side each
species has at most one prey and on the $x$ side at most one predator.
The same alternatives cover outer branches detached by deleting an
endpoint. Lemma~\ref{special} therefore forces all projections constant.

Consequently all segment vertices vary. A fall at $x$ requires a fall
of $c_{L-1}$, since a fall of any outer prey would propagate to a leaf
despite reduced predation. Project the entire outward predator forest
at $\min y$ as in Lemma~\ref{special}. Each outer predator has a lower
bound attained whenever $y$ is minimal. Thus their total pressure has
the same property. Comparing a step down to that minimum with any row
of larger $y$ again gives $y=\min y$ whenever $c_1=\max c_1$.
The two-turn proofs for gaps one, two and four use just these two
facts and the interior balances.
\end{proof}

\begin{theorem}\label{obligate}
On the same tree suppose $b_{c_i}\le0$ for $2\le i\le L-1$.
Then every departure graph is acyclic, regardless of $L$.
\end{theorem}
\begin{proof}
By Corollary~\ref{branches} it suffices to consider $L\ge3$.
As above all segment abundances vary in a proposed cycle. Write
$m_i=\min c_i$, $M_i=\max c_i>0$ and begin with
$c_1=M_1\Rightarrow c_0=m_0$.

Suppose for an odd index $1\le i\le L-2$ that the maximum of $c_i$
requires its prey to be minimal. Then $c_i$ cannot depart. Its sole
predator $c_{i+1}$ would be absent at that target for lack of food.
Relative to the balance at $M_i$, there would be at least as much
food, no predation and strictly less damping. This contradicts the
departure inequality. Hence $c_i$ is always positive. Comparing its
balances now gives
\[
 c_{i+1}=m_{i+1}\quad\Longleftrightarrow\quad c_i=M_i.
\]
Indeed the food is fixed at its minimum whenever $c_i=M_i$, and
away from that maximum smaller damping requires more predation.

If $i+1\le L-2$, then $c_{i+1}$ also stays positive. At a departure
it would have maximal food by the equivalence and no predator because
$c_{i+2}$ requires prey. Compare with any positive occurrence.
Its balance at minimum abundance therefore yields
\[
 c_{i+2}=M_{i+2}\quad\Longleftrightarrow\quad c_{i+1}=m_{i+1},
\]
since food is then maximal and damping smallest. This advances the
induction by two.

For even $L$, the maximum of $c_{L-1}$ requires the minimum of
$c_{L-2}$. By Lemma~\ref{middle} it cannot increase into that row.
Propagating backwards contradicts variation. For odd $L$, the minimum
of $c_{L-1}$ requires maximal food. If that minimum is zero, take its
departure. Through absence and return the top predator cannot decrease.
The departure had maximal food, so a return to positive abundance is
impossible. Thus $c_{L-1}$ stays positive. Its balance makes the top
predator maximal exactly at $c_{L-1}=m_{L-1}$. From this maximum the top
predator cannot decrease, again a contradiction.
\end{proof}

The first six-vertex example in the table has negative growth for
every consumer and positive growth for both basal species. It has
three turns. Hence the restriction to a single directed segment
between two turns is substantive.

\section{A shared prey with several top predators}

The pressure comparison for three adjacent turns gives one more
family beyond paths. Here the shared species may itself consume
several prey.

\begin{proposition}
On a tree suppose every species except $z$ has at most one predator,
and each predator of $z$ has no predator. Then the departure graph
is acyclic.
\end{proposition}
\begin{proof}
Write $r_z=b_z-d_z z+f-\Psi$ with $f$ the total food input and $\Psi$
the total predation pressure. If $z$ does not fall, none of its
predators can fall. A fall would force a different prey to decrease,
which propagates down a private prey tree to an impossible decrease
at a leaf. If $z$ falls, none of its prey can fall by the same argument.
Thus $f$ does not diminish, and the nonpositive target rate forces
$\Psi$ to rise strictly. It follows that $\Psi$ is nondecreasing and
a closed walk forces $z$ constant. Remove $z$, shift the remaining
intercepts and apply Lemma~\ref{special}.
\end{proof}

The companion paper \emph{Food webs that exclude invasion cycles}
asks which undirected graphs forbid cycles for all orientations.
A remaining problem is to classify oriented trees with several
shared prey and several generalist consumers. The minimal examples
on paths exclude any criterion based only on containment of a bounded
list of literal oriented subtrees.

\section*{Research disclosure}
OpenAI Codex developed the mathematical arguments, wrote the verification
code and prepared this manuscript. Claude Opus 5.6 and Fable 5.2 reviewed
earlier material. Both reviews identified an invalid inference about adjacent turns in
an earlier draft. The pressure argument here repairs it. Selected order
implications have separate Lean checks. The full proof is analytic with
eight finite witnesses verified over the rationals.
 This work is entirely AI-generated. No human authorship, understanding or verification is claimed. Josh Winters accepts responsibility for the deposit.

\end{document}